\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newcommand{\PaperFullLeanAssuranceStatus}[1]{%
  \PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} #1}}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\hypersetup{pdftitle={Exact mean exceedance for capped Bernoulli weights at bias one third},pdfsubject={Preprint, Version 1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Bin}{\operatorname{Bin}}
\allowdisplaybreaks[1]
\PaperTitle{Exact mean exceedance for capped\\Bernoulli weights at bias one third}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{30 December 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(M\ge22\) and let \(M\) positive weights, each strictly less
than \(1/3\), sum to one. For independent Bernoulli variables of common
bias \(1/3\), we determine the minimum probability that their weighted
sum reaches its mean. Write \(h\) for the largest odd integer at most
\(M-1\) and \(u_h\) for the probability of a strict majority among \(h\)
such Bernoulli variables. The minimum is \(1/3+(2/3)u_h-(1/3)(2/3)^h\).
We characterize all minimizing events and give the leading asymptotic
of the surplus. The proof combines a three-color argument, a biased
Fourier estimate and a comparison of complementary subset layers.
\end{abstract}
\PaperFullLeanAssuranceStatus{Lean checks formal statements of Theorem 1,
Corollary 1 and the examples in Section~6.1, sometimes by a different
argument. The project rebuilt the proofs from source and audited their
axioms. The results remain provisional because no qualified mathematician
has yet examined the paper or its agreement with the formal statements. ChatGPT supplied
the initial theorem and proof. Codex prepared and checked the manuscript.
Claude reviewed the proof and checked the scope of the Lean verification.}

\section{Introduction and statement}
The Milojevi\'c--Sudakov problem~\cite{ms} concerns the probability that
a weighted sum of independent Bernoulli variables reaches or exceeds
its mean. At bias \(1/3\), a uniform random allocation of the weights to
three colors shows that the weak probability is at least \(1/3\),
by the reciprocal-bias argument of Alon, Emek, Feldman and
Tennenholtz~\cite[remark after Lemma 4.3]{aeft}.
Liu~\cite[Theorem 1.1 and Corollary 1.3]{liu} addresses the qualitative bound and its equality cases, including
strict positivity of the surplus under a singleton weight cap.
Rasskazov~\cite[Theorem 1.1]{rasskazov} gives the same qualitative bound
and equality cases. Fan and Chen~\cite[Corollary 5.2]{fanchen}
bound the probability of the symmetric difference between the weak
event and a largest-coordinate event by a constant times the surplus
for \(0<p\le1/4\). Wen and Lv~\cite[Theorem 1.3]{wenlv} prove the
weak bound up to \(1/4+\eta\) for some \(\eta>0\).
At \(p=1/3\) we fix the number of positive weights and ask how much
larger the weak probability must be when each weight is below the mean.

An earlier candidate result~\cite{surplus} gives a sharp surplus bound
uniform over \(0<p\le1/3\) with at most seven terms. Another candidate~\cite{twovalued} bounds the weak probability
below by \((67/64)p\) for \(0<p\le1/3\) when the positive weights
take at most two values and the maximum is repeated. Here the
minimizing weights have a unique maximum. This leaves room for the
minimum surplus to tend to zero. The extremal event has a distinguished bit and an odd majority block.

\begin{theorem}\label{thm:main}
Let \(p=1/3\), \(q=2/3\), \(M\ge22\), and
\(0<w_i<p\) with \(\sum_{i=1}^M w_i=1\). Let \(B_i\) be independent
Bernoulli(\(p\)) variables, and put \(F(w)=\Prob(\sum_i w_iB_i\ge p)\).
For \(j\ge0\) define
\[
 u_j=\Prob(\Bin(j,p)>j/2)+\tfrac12\Prob(\Bin(j,p)=j/2).
\]
If \(n=M-1\) and \(h\) is the greatest odd integer at most \(n\), then
\begin{equation}\label{eq:minimum}
 \min_w F(w)=p+q u_h-pq^h .
\end{equation}
The minimum is attained. Up to permuting coordinates, every minimizing
event has the following form. If a distinguished largest-weight bit
is zero, success requires a strict majority among \(h\) designated
bits. If it is one, success requires at least one hit among those bits.
When \(n=h+1\) the one extra bit is irrelevant.

More precisely, write \(h=2r+1\), let the distinguished weight be
\(a=p-d\), and order the \(h\) designated weights as \(v_1\le\cdots\le v_h\).
Let \(\delta\) denote the extra weight when \(n=h+1\), and set \(\delta=0\)
when it is absent. Within the stated admissible domain the minimizing
vectors are exactly those admitting such a labeling with
\begin{equation}\label{eq:region}
 0\le\delta<d<v_1,\qquad
 \delta+\sum_{j=r+2}^{2r+1}v_j<p<
 \sum_{j=1}^{r+1}v_j .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:asymptotic}
The minimum surplus in~\eqref{eq:minimum} is strictly positive, and
as \(M\to\infty\) it is asymptotic to
\[
 \frac{4}{3\sqrt{\pi h}}\left(\frac{2\sqrt2}{3}\right)^h.
\]
\end{corollary}

Write a largest weight as \(p-d\). Let \(U\) be the probability
that the remaining sum reaches \(p\), and \(L\) the probability that
it falls below \(d\). Conditioning on that bit gives \(F=p+qU-pL\). The attaining example has
\(U=u_h\) and \(L=q^h\). At a minimum, any excess \(U-u_h\) must
therefore be offset by at least as much gain \((L-q^h)/2\).

A large influence helps restrict the sizes of the low sets. The main step
in Section~\ref{sec:mainstep} then shows that if the excess is positive,
the low sets cannot supply enough gain. This forces \(U=u_h\) and
leads to the equality cases.

\section{Conditioning, majority and exclusion}
Choose a largest weight \(a=p-d\). The remaining \(n\) coordinates
have total weight \(2p+d\). A subset of them is called high if its
weight is at least \(p\), and low if its weight is strictly less than
\(d\). Write \(U,L\) for the corresponding probabilities under
independent Bernoulli(\(p\)) bits. Conditioning gives
\begin{equation}\label{eq:condition}
 F=p+qU-pL.
\end{equation}
Every complementary pair includes a high set. The mass of the
larger-cardinality member is smaller, since \(q>p\). Paying the
smaller mass of each complementary pair gives \(U\ge u_n\), with one
half of the central layer counted when \(n\) is even. Moreover, if a
low set of size \(s\) is deleted, the remaining total exceeds \(2p\).
The high event on these remaining coordinates implies the original
high event, so
\begin{equation}\label{eq:deletion}
 U\ge u_{n-s}.
\end{equation}

Two elementary identities, valid for \(r\ge1\), are
\begin{equation}\label{eq:majority}
 u_{2r}=u_{2r-1},\qquad
 u_{2r-1}-u_{2r+1}=\frac{q-p}{2}\binom{2r}{r}(pq)^r.
\end{equation}
For the first, condition on the extra bit in a binomial of size \(2r\)
and use \(p\Prob(X=r-1)=q\Prob(X=r)\) for \(X\sim\Bin(2r-1,p)\).
For the second, condition on two extra bits. The gain in majority
probability is \(p^2\Prob(X=r-1)\) and the loss is
\(q^2\Prob(X=r)\). Subtraction and
\(\binom{2r-1}{r}=\tfrac12\binom{2r}{r}\) give the stated identity.
In particular \(u_n=u_h\), and \(u_j\) is nonincreasing.

\paragraph{Attainment.}
Choose \(d=p/(4h)\), take \(\delta=0\) if \(n=h\) and \(\delta=d/2\)
otherwise. Use \(a=p-d\), \(h\) equal weights
\(v=(2p+d-\delta)/h\), and the extra weight \(\delta\) if present.
They sum to one, and \(0<d<v<a<p\) for \(h\ge21\).
For at most \((h-1)/2\) majority bits, even including the extra weight,
the sum is below \(p\), because
\[
 2p-(h-1)d-(h+1)\delta>0.
\]
For at least \((h+1)/2\) majority bits, the sum exceeds \(p\), because
\(2p+(h+1)(d-\delta)>0\). Thus \(U=u_h\) and \(L=q^h\).
This gives the upper bound in~\eqref{eq:minimum}.

\begin{lemma}\label{lem:exclusion}
For every admissible vector, \(L\le8U^2\), and
\((F-p)/q\ge U(1-4U)\).
\end{lemma}
\begin{proof}
For a related exclusion coupling with a spectral estimate see
Liu~\cite[Lemma 2.4]{liu}. Here we use a one-coordinate norm inequality.
Allocate each of the \(n\) remaining weights independently to one of
three equiprobable colors. Let \(A,B\) be the sets of the first two
colors. Conditional on a low \(A\), the residual weight exceeds \(2p\),
and its two remaining color classes are exchangeable. At least one
is high, so \(\Prob(A\text{ low},B\text{ high})\ge L/2\).

For one coordinate, the conditional expectation \(Kf(b)=\E(f(A)\mid B=b)\)
has the form \(K(f_0,f_1)=((f_0+f_1)/2,f_0)\).
Norms use the marginal masses \(q,p\).
Writing a nonnegative \(f\) as \((x^2,y^2)\), we have
\[
\begin{aligned}
36\|f\|_{3/2}^3&=16x^6+16x^3y^3+4y^6,\\
36\|Kf\|_3^3&=3(x^2+y^2)^3+12x^6.
\end{aligned}
\]
Their difference is \((x-y)^4(x^2+4xy+y^2)\ge0\).
Conditioning on \(B\) and applying H\"older's inequality gives
\[
 \E[f(A)g(B)]=\E[(Kf)(B)g(B)]
 \le\|Kf\|_3\|g\|_{3/2}\le\|f\|_{3/2}\|g\|_{3/2}.
\]
This inequality holds for a product of \(n\) coordinate pairs: condition
on the first \(n-1\) pairs and apply the one-coordinate inequality on
the last pair. The two resulting functions are the conditional
\(3/2\)-norms of \(f,g\) on their own last coordinates. Apply induction
to these functions. The \(3/2\)-norm of either conditional norm equals
the original \(3/2\)-norm, by iterated expectation.

Taking the two event indicators gives
\(L/2\le (LU)^{2/3}\), hence \(L\le8U^2\) also when \(L=0\).
Equation~\eqref{eq:condition} gives the second assertion.
\end{proof}

\section{A large leading influence}
\label{sec:influence}
The aim is to bound \(U\), the success probability with the largest
coordinate fixed at zero. We first bound the error \(R\) of the affine
approximation to the success indicator. This rules out an interval of
influences. A characteristic-function estimate then rules out the case
where every influence lies below that interval. The largest coordinate
therefore has large influence, which bounds \(U\) and allows
Section~\ref{sec:small} to restrict the sizes of low sets.

A minimizer exists because the attainable domain is nonempty and only
finitely many Boolean success events are possible. Every minimizer is
tie-free at threshold \(p\). Indeed any tied subset is nonempty and
proper. Transferring sufficiently small positive weight from a member
to a nonmember preserves the open weight constraints and every strict
threshold sign, while making that subset lose. No strict loser
becomes a winner, and the lost subset has positive probability.
This contradicts minimality.

For a minimizing vector let \(f\) be the success indicator and
\(\mu=\E f=F\). Define its monotone influences as
\[
 I_i=\E[f(1,B_{-i})-f(0,B_{-i})].
\]
For related spectral and affine estimates see Liu~\cite[Sections 5.3 and 5.4,
Theorem 5.3]{liu}. Here a single frequency suffices, whereas
Liu~\cite[Appendix E.2, Lemma E.3]{liu} uses two.

The centered products of \((B_i-p)/\sqrt{pq}\) form an orthonormal
basis indexed by subsets of \(\{1,\ldots,M\}\). Write
\(W_j=\sum_{|A|=j}\widehat f(A)^2\) for its squared Fourier mass
at degree \(j\). The affine projection and its squared error are
\[
 g=\mu+\sum_i I_i(B_i-p),\quad
 V=pq\sum_i I_i^2=W_1,\quad
 R=\sum_{j\ge2}W_j=\mu(1-\mu)-V.
\]
The difference \(D_i f=f(1,B_{-i})-f(0,B_{-i})\) is Boolean.
For \(i\notin A\), conditioning on the other bits gives
\(\widehat f(A\cup\{i\})=\sqrt{pq}\,\widehat{D_i f}(A)\).
Parseval for the variance of \(D_i f\) now gives
\begin{equation}\label{eq:derivative}
 pqI_i(1-I_i)=\sum_{\substack{A\ni i\\|A|\ge2}}\widehat f(A)^2\le R.
\end{equation}
A largest weight realizes a largest influence: for two ordered
weights \(w_i\ge w_j\), the value of \(f(10)\) is at least that of
\(f(01)\) with all other bits fixed. Their difference, averaged over
the other bits, is \(I_i-I_j\).

Allocate all \(M\) coordinates to three equiprobable colors and let
\(T\) count successful colors. Distinct colors have standardized
one-coordinate correlation \(-1/2\). Product independence and
centering give zero cross expectation for unequal Fourier subsets
and \((-1/2)^j\) for identical subsets of size \(j\). Adding three
variances and six cross terms gives
\begin{equation}\label{eq:variance}
 \operatorname{Var} T
 =3\sum_{j\ge1}(1+2(-1/2)^j)W_j\ge\tfrac94 R .
\end{equation}
The degree-one coefficient vanishes, while every degree \(j\ge2\)
has coefficient at least \(9/4\). Tie-freeness and total weight one
imply \(T\in\{1,2\}\). Since \(\E T=3\mu\), for \(s=\mu-p\) we have
\(s\ge0\) and \(\operatorname{Var}T=3s(1-3s)\).
The attaining vector bounds \(s\le q u_h\). Using \(u_h\le u_{21}<0.05573\)
and monotonicity of the variance polynomial for \(s<1/6\) yields
\[
 R\le\tfrac43 s(1-3s)\le\tfrac89u_h(1-2u_h)<0.0441,
 \qquad V>2/9-0.0441 .
\]
For the last inequality, \(\mu\) lies between \(1/3\) and \(1/2\).
By~\eqref{eq:derivative}, no influence lies in
\([0.28,0.72]\), since \(pq(0.28)(0.72)=0.0448\).

To show that a large influence exists, use the integer values of
\(f\), the cosine lower bound, and independence to obtain
\begin{equation}\label{eq:characteristic}
 1-2\pi^2 R\le|\E e^{2\pi i g}|
 =\prod_i(1-4pq\sin^2(\pi I_i))^{1/2}.
\end{equation}
Indeed the exponential equals \(e^{2\pi i(g-f)}\) pointwise.
For the product, the constant phase has modulus one and
\(\lvert q+pe^{2\pi i I_i}\rvert^2=1-4pq\sin^2(\pi I_i)\).
Also \(\sum_i I_i^2=V/(pq)\).
For \(0\le t\le0.28\), concavity of sine and the estimate
\[
 \sin(0.28\pi)\ge 0.28(3.14)-(0.28\cdot22/7)^3/6
 > (8/3)(0.28)
\]
give \(\sin(\pi t)\ge (8/3)t\).
If all \(I_i<0.28\), the product in~\eqref{eq:characteristic}
is at most \(\exp(-128V/9)<0.08\) by \(1-x\le e^{-x}\).
Meanwhile \(1-2\pi^2R>0.12\).
The numerical inequalities follow from \(3.14<\pi<22/7\) and
the positive Taylor sum through degree 10 of the exponential at
\((128/9)(2/9-0.0441)\), which exceeds \(12.5\).
This is a contradiction, so the chosen largest coordinate has
influence \(I>0.72\).

The conditional success probability with its bit zero is \(U\),
and \(\mu=U+pI\). Hence \(U<p+q(0.05573)-p(0.72)<0.131\).
By Lemma~\ref{lem:exclusion} and the attainable upper bound,
\begin{equation}\label{eq:quadratic}
 f_*(U)\le u_h,\qquad f_*(x):=x(1-4x).
\end{equation}
Because \(f_*\) is concave and \(f_*(0.131)=0.062356>u_h\),
for every \(0<b<0.131\) with \(f_*(b)>u_h\) we must have \(U<b\).
This implication uses the entire interval \([b,0.131]\).

\section{The main comparison of low layers and excess}
\label{sec:mainstep}
Put \(E_0=U-u_h\ge0\). Minimality and the attaining vector give
\begin{equation}\label{eq:budget}
 E_0\le (L-q^h)/2.
\end{equation}
It remains to show that whenever \(E_0>0\), the possible gain
\((L-q^h)/2\) is strictly smaller than \(E_0\). We charge the
low-layer probabilities to positive excesses in complementary pairs.
For even \(n\), the baseline \(q^h\) already includes the probability
of the empty set and one singleton, so additional low singletons
require a separate estimate.

A low singleton when \(n\) is odd, or a low pair when \(n\) is even,
implies \(E_0\ge u_{h-2}-u_h\) by~\eqref{eq:deletion}
and~\eqref{eq:majority}. Even parity needs a further estimate.

\begin{lemma}\label{lem:parity}
If \(n=2r=h+1\) and there are two distinct low singletons, then
\(E_0\ge u_{h-2}-u_h\).
\end{lemma}
\begin{proof}
Let \(i,j\) be the two indices. Consider each unordered complementary
partition \(C,D\) of the other \(2r-2\) indices into two
\((r-1)\)-sets. If one of \(C,D\) is high, its full complementary
pair pays an excess over the smaller baseline of at least
\[
 p^{r-1}q^{r+1}-p^{r+1}q^{r-1}=\tfrac32(pq)^r.
\]
If neither is high, delete \(i\). The residual total exceeds \(2p\),
so \(C\cup\{j\}\) must be high because its complement \(D\) is not.
Likewise \(D\cup\{j\}\) is high because \(C\) is not.
Deleting \(j\) similarly gives two high sets
\(C\cup\{i\}\) and \(D\cup\{i\}\). These form two fully high
central complementary pairs of the original \(n\)-cube, whose
total excess is \(2(pq)^r\).
Different partitions charge different global complementary pairs,
since removing \(i,j\) recovers the partition. The two types also
charge different cardinalities. There are
\(\tfrac12\binom{2r-2}{r-1}\) partitions. Their total gives
\[
 E_0\ge\tfrac34\binom{2r-2}{r-1}(pq)^r
       =u_{h-2}-u_h
\]
by~\eqref{eq:majority}.
\end{proof}

\subsection{Only the smallest low layers can occur}
\label{sec:small}
We show that \(U<u_{h-6}\) using the initial values in Table~\ref{tab:majority}.

\begin{table}[!ht]
\centering
\caption{Exact majority probabilities, with denominator \(3^j\).}
\label{tab:majority}
\begin{tabular}{rr}
\toprule
\(j\)&\(3^ju_j\)\\
\midrule
15&1,266,027\\
17&9,746,883\\
19&75,275,227\\
21&582,881,971\\
23&4,523,575,371\\
\bottomrule
\end{tabular}
\end{table}
For \(h=21,23\), direct fraction comparison gives
\(f_*(u_{h-6})>u_h\). For larger odd \(h=2t+1\), the first term of
the upper tail is bounded by
\(2\binom{2t}{t}p^{t+1}q^t\), and subsequent term ratios are at most
\(p/q=1/2\). Hence \(u_h\le4\binom{2t}{t}p^{t+1}q^t\).
Equation~\eqref{eq:majority} gives
\(u_{h-2}-u_h=\tfrac12\binom{2t}{t}p^{t+1}q^t\),
so \(u_{h-2}\ge(9/8)u_h\).
For \(h\ge25\), \(u_{h-6}\le u_{19}<0.065\), and
\[
 f_*(u_{h-6})\ge0.74(9/8)^3u_h>u_h.
\]
In every case \(u_{h-6}\le u_{15}<0.131\), so the implication
following~\eqref{eq:quadratic} gives \(U<u_{h-6}\).
Deleting any low set of size at least five when \(n=h\), or at least
six when \(n=h+1\), would give \(U\ge u_{h-5}=u_{h-6}\).
Thus all low sets have size at most four for odd \(n\) and at most
five for even \(n\).

\subsection{Uniform comparison of the layers}
Set \(P_j=\binom nj p^j q^{n-j}\), and let \(H_j,L_j\) be the
fractions of \(j\)-subsets that are high and low, respectively.
Each smaller high set pays in its complementary pair at least
its own mass minus its complement's mass. These pairs are disjoint,
and all other excesses are nonnegative. Therefore
\begin{equation}\label{eq:layer-excess}
 E_0\ge\sum_{j<n/2}(P_j-P_{n-j})H_j.
\end{equation}
For \(s+j+k=n\), partition the indices uniformly into labeled
parts of sizes \(s,j,k\). If the first part is low, the remaining
total exceeds \(2p\) and at least one other part is high.
Uniform marginals and the union bound yield \(L_s\le H_j+H_k\).

For odd \(n\) cover \(s=1,2,3,4\), and for even \(n\) cover
\(s=2,3,4,5\). For each \(s\) split \(n-s\) into its floor and
ceiling halves, except that for even \(n\) and \(s=4\) use
\((j,k)=((n-6)/2,(n-2)/2)\).
All selected indices are strictly below \(n/2\).
Let \(A_j\) be the sum of \(P_s/2\) over the occurrences of \(j\)
in these pairs, counting both occurrences if the split is equal.
Then half the covered low-layer mass is at most \(\sum_j A_jH_j\).
The exceptional even split avoids overloading the central layers.
For \(n=22\) and \(s=4\), the equal split would add \(P_4\) to
\(A_9\), making \(A_9/(P_9-P_{13})=25664/24225>1\).
Instead, a low four-set leaves 18 indices. In a split of sizes
\(8\) and \(10\) at least one part is high. The layer charge \(P_4/2\)
thus contributes to both \(A_8\) and \(A_{10}\), giving the
base ratios in Table~\ref{tab:layers}.

Table~\ref{tab:layers} gives the eight base splits. For example,
at \(n=21\) the split \((9,9)\) for \(s=3\) contributes twice to
\(A_9\). Including the other rows gives
\(2A_9=P_2+2P_3+P_4\).

\begin{table}[!htbp]
\centering
\caption{Base splits \((j,k)\) for each low-layer size \(s\), and the
resulting ratios \(A_j/(P_j-P_{n-j})\).}
\label{tab:layers}
\begin{tabular}{rr@{\qquad}rr@{\qquad\qquad}rrr}
\toprule
\multicolumn{2}{c}{\(n=21\)} & \multicolumn{2}{c}{\(n=22\)}
  & \multicolumn{3}{c}{Ratios}\\
\cmidrule(lr){1-2}\cmidrule(lr){3-4}\cmidrule(l){5-7}
\(s\)&\((j,k)\)&\(s\)&\((j,k)\)&\(j\)&\(n=21\)&\(n=22\)\\
\midrule
1&\((10,10)\)&2&\((10,10)\)&8&\(128/527\)&\(3584/6885\)\\
2&\((9,10)\)&3&\((9,10)\)&9&\(22208/29393\)&\(13504/24225\)\\
3&\((9,9)\)&4&\((8,10)\)&10&\(896/4199\)&\(3392/4199\)\\
4&\((8,9)\)&5&\((8,9)\)&&&\\
\bottomrule
\end{tabular}
\end{table}

Each occurrence for \(s,j\) at \(n\) shifts to \(s,j+1\) at \(n+2\).
Since \(P_{n-j}/P_j=(p/q)^{n-2j}\), the factor relating this
ratio to \(P_s/P_j\) stays fixed. Expanding the two binomial
coefficient ratios shows that \(P_s/(P_j-P_{n-j})\) is multiplied by
\begin{equation}\label{eq:propagate}
 \frac{2(j+1)(n+1-j)}{(n+2-s)(n+1-s)}
 \le\frac{(n+2)^2}{2(n-3)(n-4)}<1 .
\end{equation}
Here \(s\le5\) and the factors \(j+1\) and \(n+1-j\)
sum to \(n+2\). The final inequality is equivalent to
\(n^2-18n+20>0\), valid for \(n\ge21\). Contributions to each
coefficient shift together, so all their sums stay below \(0.82\),
the strict upper bound for Table~\ref{tab:layers}.
Since \(H_j\ge0\), the ratios and~\eqref{eq:layer-excess} give
\[\sum_{j<n/2} A_jH_j\le 0.82\sum_{j<n/2}(P_j-P_{n-j})H_j\le 0.82 E_0.\]

For odd \(n\) this accounts for the entire \((L-q^h)/2\), since
the empty set is low and \(q^h=P_0\). For even \(n\),
\(q^h=P_0+pq^{n-1}\). If \(\ell\) singletons are low, the additional
term is \((\ell-1)pq^{n-1}/2\). For \(\ell\le1\) it is nonpositive.
For \(\ell\ge2\), Lemma~\ref{lem:parity} bounds \(E_0\) below
by \(u_{h-2}-u_h\). Since \(\ell\le n\), the ratio of the additional
term to \(E_0\) is at most
\[
 \frac{(n-1)pq^{n-1}}{2(u_{h-2}-u_h)}.
\]
At \(n=22\) this is \(3584/46189<0.18\), where
\(0.18=1-0.82\) is the fraction left by the first estimate.
Using~\eqref{eq:majority}, the ratio is multiplied under \(n\mapsto n+2\)
by \(n(n+1)/(2(n-1)^2)<1\), since \(n^2-5n+2>0\).
For even \(n\) both costs are fractions of the same excess \(E_0\).
Their sum is at most \((0.82+3584/46189)E_0\), strictly below
\(E_0\) when it is positive. In either parity class, if \(E_0>0\), we obtain
\((L-q^h)/2<E_0\), contradicting~\eqref{eq:budget}.
Therefore \(E_0=0\).

\section{The minimizing event and asymptotic}
We now have \(U=u_h\) and, by minimality, \(L\ge q^h\).
For odd \(n\) a nonempty low set would contain a low singleton,
forcing \(E_0>0\) by~\eqref{eq:deletion}. Hence \(L=q^h\).
For even \(n\), the same argument excludes low pairs and
Lemma~\ref{lem:parity} excludes two low singletons.
There must be one low singleton, since \(L\ge q^h>q^n\).
Again \(L=q^h\), establishing~\eqref{eq:minimum}.

If \(n\) is odd, equality in the complement-pair bound requires
that each pair pay exactly its strictly smaller probability.
Consequently the high sets are precisely the strict majorities.
For even \(n\), delete the unique low singleton. On the remaining
\(h\) coordinates the high probability is at least \(u_h\) by
the complement-pair estimate and at most \(U=u_h\) by monotonicity.
It is therefore the strict-majority event. Restoring the deleted
coordinate cannot create any further winning pattern: every such
pattern has positive probability and the high probability is unchanged.
The low event is precisely zero hits among the \(h\) designated bits
in both parity classes. Conditioning on the distinguished bit proves
the claimed event classification.

For the numerical description~\eqref{eq:region}, the low event requires
\(\delta<d\) and each designated weight at least \(d\). Equality with
\(d\) would be a tied threshold with the distinguished bit present,
which is impossible at a minimum. The \(r\) largest designated weights
together with the extra weight, if present, must sum to less than \(p\).
The \(r+1\) smallest designated weights must sum to more than \(p\)
by tie-freeness.
These are exactly~\eqref{eq:region}. Conversely, with the distinguished bit zero, even the
\(r\) largest designated weights plus \(\delta\) fall short of \(p\).
Any \(r+1\) designated hits suffice. With that bit one, the remaining
sum must reach \(d\). Each designated hit suffices and \(\delta\)
alone falls short. Since \(r\ge2\), the largest \(r\) include
\(v_h\) and \(v_{r+2}\). Thus \(v_h+v_{r+2}<p\), and
\(v_{r+2}>d\) gives \(v_h<p-d\). The distinguished weight is
therefore the unique maximum.
This completes the proof of Theorem~\ref{thm:main}.

\begin{proof}[Proof of Corollary~\ref{cor:asymptotic}]
For \(h=2r+1\), the first term of the binomial upper tail is
\(a_r=\binom{2r+1}{r+1}p^{r+1}q^r\).
By Stirling's formula,
\(a_r\sim 2p(4pq)^r/\sqrt{\pi r}\).
The ratios of subsequent terms are at most \(1/2\) and tend to
\(1/2\) at each fixed offset from the first term as \(r\to\infty\).
Comparison with the geometric series gives \(u_h/a_r\to2\).
Writing \(\theta=2\sqrt2/3\), we obtain
\(u_h\sim 2\theta^h/\sqrt{\pi h}\) and
\(q^h=o(\theta^h/\sqrt h)\). The asserted asymptotic follows.

For finite \(h\ge21\), choose one element from each of \(r\) disjoint
pairs and the last element to see \(\binom{2r+1}{r+1}\ge2^r\).
Since \(2p=q\), \(a_r\ge p q^{2r}\). Further terms of the
tail are positive, yielding \(q u_h>p q^h\).
\end{proof}

\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
The cutoff \(M\ge22\) comes from the estimates in
Sections~\ref{sec:influence} and~\ref{sec:small} and the two base
layer comparisons. Extending the formula to every smaller support
is impossible. For \(M=6\), take four weights \((1-2t)/4\) and two
weights \(t\), with \(0<t<1/18\). One large hit plus both small
hits is below \(p\), and two large hits suffice. The probability
is \(11/27\), with surplus \(2/27\), below the extrapolated
formula \(70/729\).

In fact the formula fails throughout \(6\le M\le13\).
Take four weights \(11/48\) and \(M-4\) weights \(1/[12(M-4)]\).
One large hit with all small hits weighs only \(15/48<p\), whereas
two large hits suffice. The probability is again \(11/27\).
For \(h=5,7,9,11\), the extrapolated surplus exceeds \(2/27\).
This follows from \(u_5=17/81\) and three applications
of~\eqref{eq:majority}.
The least \(M_0\) for which the formula holds at every \(M\ge M_0\)
lies between 14 and 22.
At \(M=22,23\), the exact surplus is \(43098770/1162261467\).
The result depends on weak success at bias \(1/3\) and on the strict
weight cap.

\subsection{Research standard, status and verification}
Theorem~\ref{thm:main} and Corollary~\ref{cor:asymptotic} are candidates
under the author's own AI Assisted Mathematical Research Public
Release Standard (AIM-R), version 2.6, editorial edition 2~\cite{aimr}.
\path{lean/THEOREM_MAP.md} links each claim to its Lean proof. For related exclusion and
spectral methods see Liu~\cite[Lemma 2.4, Sections 5.3 and 5.4, Appendix E.2]{liu}.
The exposition follows the organization and readability guide~\cite{guide}.

\subsection{AI assistance and actual human assessment}
ChatGPT (Astra) supplied the initial theorem and proof. Codex examined
the argument, developed the exact checks, formalized the results and
prepared the manuscript. Claude (Anthropic) derived the minimizing conditions from the problem
statement before reading an earlier draft. In later reviews Claude
reconstructed the written proof, checked the formal statements and
identified gaps in the Lean coverage and theorem map of Version 0.6.
ChatGPT (OpenAI) reviewed the proof, exposition and saved evidence
of earlier drafts.
The author directed the work and retains responsibility for the manuscript and corrections. No qualified human
mathematical examination or unbriefed specialist reading is recorded.

\subsection{Tools and computational resources}
Lean 4.19.0 checks both results, the uniqueness of the maximum in
Section~5 and the examples in Section~6.1.
Lean obtains the bounds in~\eqref{eq:derivative} and~\eqref{eq:variance} by induction on coordinates
in place of the Fourier expansions, using~\eqref{eq:derivative} only for the leading
coordinate. The limit proof uses the Wallis product. The project rebuilt the proofs from source and audited the axioms
with pinned Lean and mathlib inputs.
Python checks the finite margins by exact rational arithmetic.

\subsection{Reproducibility and supporting material}
The Version 1 support archive includes the LaTeX and Lean sources.
See \path{lean/THEOREM_MAP.md} for the declarations and \path{lean/REPLAY.md}
for the pinned Windows replay and a portable source check.
See \path{verification/VERIFICATION.md} for the evidence and its limits.

\subsection{Reuse and declarations}
The author dedicates the original manuscript and supporting work to the
public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}.
Third-party works retain their own terms.

\subsection{Comments and Corrections}
Comments, questions and suggested corrections are welcome at
\url{https://tally.so/r/XxVr7O}. Please identify the edition and the
relevant statement or page. Released editions are preserved, and
substantive corrections are linked to the versions they affect.

\end{document}